\documentclass[11pt,leqno,letterpaper]{amsart}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks,
 pdftitle={The stabilized set of p's in Krivine's theorem},
 pdfauthor={Contributor: Kevin Beanland},
 pdfsubject={Finite block representability and stabilized Krivine sets},
 pdfkeywords={Banach spaces, Krivine sets, finite block representability}]{hyperref}

\newtheorem*{mainthm}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{prop}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem*{notation}{Notation}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\K}{\mathcal K}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\bn}[1]{\Big\lVert #1\Big\rVert}
\newcommand{\la}{\lambda}
\newcommand{\eps}{\varepsilon}
\newcommand{\rv}[1]{r_{s(#1)}}
\newcommand{\laa}{(\la_i)_{i=1}^m}
\allowdisplaybreaks[1]

\title[The stabilized set of $p$'s in Krivine's theorem]
{The stabilized set of $p$'s in Krivine's theorem}
\author[]{Contributor: Kevin Beanland}
\dedicatory{\normalfont\small Washington and Lee University\\[-2pt]
  \href{mailto:beanlandk@wlu.edu}{\texttt{beanlandk@wlu.edu}}}
\date{January 2, 2027}

\begin{document}
\begin{abstract}
For every nonempty closed subset \(F\) of \([1,\infty]\) we
construct a Banach space \(X\) with a \(1\)-unconditional basis so
that the Krivine set of every infinite dimensional block subspace
of \(X\) is \(F\). If \(F\) contains at least two points, the
space can be taken to be reflexive.
\end{abstract}
\maketitle
\vspace{-\baselineskip}
\begin{quote}
\small
\noindent\textit{AI methodology statement.}
This paper addresses a question originally posed by Beanland,
Freeman and Motakis. The construction, proofs and exposition were
generated using OpenAI's ChatGPT. Kevin Beanland identified the
problem and directed the investigation. The contributor makes
no claim of having independently verified every argument.
The \href{https://github.com/kbeanland/stabilized-krivine-lean/tree/d876bafa006e607f0fb9db1c615de3037a8b4616}{Lean source files}
are available on GitHub. See p.~\pageref{lean-verification} for the
scope of the verification.
\end{quote}

\section{Introduction}

By Krivine's theorem \cite{K,R,L}, given a basic sequence \((x_i)_i\)
there exists a \(1\le p\le\infty\) such that for all \(n\in\N\) and
\(\eps>0\), some block sequence of \((x_i)_i\) of length \(n\) is
\((1+\eps)\)-equivalent to the unit vector basis of \(\ell_p^n\).
As usual, the case \(p=\infty\) refers to \(c_0\). The set of all
such \(p\)'s is called the Krivine set of \((x_i)_i\).
H.~Rosenthal \cite{R} showed that one can pass to a block sequence
all of whose block sequences have the same Krivine set. He asked
whether this stabilized set had to be a singleton. For a short proof of Rosenthal's stabilization result see
\cite[p.~133]{M}.

E.~Odell and Th.~Schlumprecht \cite{OS} constructed a Banach space
with an unconditional basis so that every \(1\)-unconditional basic
sequence is finitely block represented in every block sequence of
the basis. Thus the stabilized Krivine set of their space is
\([1,\infty]\). P.~Habala and N.~Tomczak-Jaegermann \cite{HT} asked whether the
stabilized Krivine set must be connected. In \cite{BFM} Beanland,
Freeman and Motakis answered this question in the negative.
In Problem~2 of \cite[p.~24]{BFM} they asked whether one could
obtain an arbitrary interval \([p_1,p_2]\) and went on to ask
\begin{quote}\itshape
\textquotedblleft More generally, which types of closed sets can be
hereditary Krivine sets?\textquotedblright
\end{quote}
We answer this question with the following theorem.

\begin{mainthm}
Let \(F\) be a nonempty closed subset of \([1,\infty]\). There exists
a Banach space \(X\) with a \(1\)-unconditional basis so that for every
infinite dimensional block subspace \(Y\) of \(X\) and every
\(1\le p\le\infty\), \(\ell_p\) is finitely block represented in
\(Y\) if and only if \(p\in F\). If \(F\) contains at least two
points then \(X\) can be taken to be reflexive.
\end{mainthm}

Conversely, every Krivine set is nonempty by Krivine's theorem
and closed by the finite dimensional comparison in Section~2.

\smallskip
Beanland, Freeman and Motakis \cite[Theorem, p.~2]{BFM} realized
\(F\) as the Krivine set of every block subspace of a reflexive
space with a \(1\)-unconditional basis when \(F\) is finite or
consists of a strictly increasing sequence \((q_n)_n\) and its
limit \(q_\omega\). In the finite case each block subspace admits
precisely the \(\ell_p\)'s for \(p\in F\) as spreading models, up to
equivalence. In the infinite case each such subspace admits every
\(\ell_{q_n}\) and the only other possibility is \(\ell_{q_\omega}\).

If \(F=\{p\}\), take \(X=\ell_p\) for \(p<\infty\) and \(X=c_0\)
for \(p=\infty\). Indeed, every normalized block sequence of the
unit vector basis is isometrically equivalent to the basis itself.
Henceforth we let \(p_1=\min F\), \(p_2=\max F\) and assume
\(p_1<p_2\).

Let us indicate the difficulty in passing from the sets considered
in \cite{BFM} to an arbitrary closed set. Suppose, for example, that
\(F=\{1\}\cup\{1+1/n:n\in\N\}\). There is no first member of \(F\)
after \(1\). Also a dense subset of a nondegenerate interval cannot
be listed in increasing order. We shall use only three orders of
functionals, irrespective of the set \(F\).

There is a further point concerning the first example. The unit
vector bases of \(\ell_{1+1/n}\), \(n\in\N\), form a strictly
increasing chain under domination. Indeed, each basis dominates
the preceding one, and the reverse domination fails by considering
sums of the first \(m\) unit vectors. Thus, by a theorem of
B.~Sar{\i} \cite{S}, if all these bases occur, up to equivalence,
as spreading models of normalized weakly null sequences in \(X\),
then \(X\) admits uncountably many inequivalent spreading models.
For our purpose it suffices to obtain finite block representations.

As in \cite{BFM}, the functionals of order-\(0\) give a lower
\(\ell_{p_2}\) estimate on normalized block sequences. To each
\(j\in\N\) we associate two exponents \(t_j\) and \(r_j\).
The \(t_j\)'s increase strictly to \(p_2\), whereas the \(r_j\)'s
run through a dense subset of \(F\setminus\{p_2\}\), each term
occurring infinitely often. The exponent \(t_j\) is used in defining
a functional of order-\(1\) of size \(j\). The exponent \(r_j\) is
used when this functional occurs in the definition of a functional
of order-\(2\). We do not require that \(t_j\) belong to \(F\).

Given \(p\) among the \(r_j\)'s, we choose arbitrarily large
\(j\) with \(r_j=p\). We want a vector on which a functional of
size \(j\) takes a large value, whereas all functionals of large
sizes \(l\) with \(r_l<p\) take small values. The estimate in
Proposition~\ref{pairs} holds for \emph{every} \(l\ne j\). Thus we
can treat all \(r_l<p\) at once, even when their supremum is \(p\).

There is a second difficulty. Suppose \(a<p<b\), where \(a,b\)
are the endpoints of a component of \([p_1,p_2]\setminus F\).
In the proof of \cite[Theorem~7.3]{BFM} one makes use of the order
of a functional which almost norms a sum of vectors. Here a single
functional of order-\(2\) may involve exponents on both sides of
the interval \((a,b)\). We shall estimate the part corresponding to
\([b,p_2]\) and combine the parts corresponding to \([p_1,a]\)
of several such functionals. The two assertions of
Lemma~\ref{coeff} are used for these two purposes.

Sections~\ref{construction} and~\ref{basic} follow the notation and
the block decomposition of Sections~3 and~4 of \cite{BFM}.
In Sections~\ref{selection}--\ref{realize} we obtain finite block
representations directly, without determining the spreading models
of \(X\). In Section~\ref{exclude} we exclude all \(p\notin F\)
and complete the proof.

\section{Preliminaries}

We follow the conventions of \cite[Section~2]{BFM}. All Banach spaces are over the
reals. For \(1\le p\le\infty\), \(p'\) is the conjugate exponent
of \(p\). We use the convention \(1/\infty=0\) and give
\([1,\infty]\) the topology induced by \(p\mapsto 1/p\). We write
\(\norm{(\la_i)_i}_p\) for the \(\ell_p\) norm of a finite sequence
of scalars, using the maximum if \(p=\infty\).

For \(x,y\) nonzero elements of \(c_{00}(\N)\) we write \(x<y\) if
\(\max\supp x<\min\supp y\). The range of \(x\), denoted by
\(\ran x\), is the smallest interval containing \(\supp x\). We use
the same notation for finitely supported functionals. A block
subspace is the closed linear span of an infinite block sequence.
A tail of a block subspace will mean the closed linear span of a tail
of the given block sequence.
If \(Y=[v_i:i\in\N]\) is a block subspace, a block in \(Y\)
will always mean a nonzero finite linear combination of the \(v_i\)'s.
Successive such blocks in the original basis are successive with respect
to \((v_i)_i\) as well, since the \(v_i\)'s have successive supports.

Two basic sequences \((x_i)_i\) and \((y_i)_i\) are
\(C\)-\emph{equivalent}, \(C\ge1\), if
\[
 \frac{1}{\sqrt C}\Big\|\sum_i\la_i x_i\Big\|
 \le\Big\|\sum_i\la_i y_i\Big\|
 \le\sqrt C\Big\|\sum_i\la_i x_i\Big\|
\]
for every finitely supported sequence of scalars \((\la_i)_i\).
We say that \(\ell_p\) is \emph{finitely block represented} in
\((x_i)_i\) if for every \(n\in\N\) and \(\eps>0\) there exists a
block sequence \((y_i)_{i=1}^n\) of \((x_i)_i\) which is
\((1+\eps)\)-equivalent to the unit vector basis of \(\ell_p^n\).
If \(Y=[x_i:i\in\N]\) we denote by \(\K(Y)\) the Krivine set of
the given block basis \((x_i)_i\).

We recall two simple observations. First, normalizing a finite
sequence which is \(C\)-equivalent to the unit vector basis of
\(\ell_p^n\) gives a sequence which is \(C^2\)-equivalent to this
basis. Secondly, given \(h\in\N\), at most \(h\) successive blocks
can meet the first \(h\) terms of a basic sequence. Thus we may take
the blocks in the above definition normalized and in any prescribed
tail. Indeed, first use \(n+h\) terms with a smaller error, discard
the first \(h\), and then normalize. Thus \(\K(Z)=\K(Y)\) for
every tail \(Z\) of \(Y\). The closedness of \(\K(Y)\) follows from the fact that for
each fixed \(n\) the equivalence constant between the unit vector
bases of \(\ell_p^n\) and \(\ell_r^n\) is at most
\(n^{2|1/p-1/r|}\).

We recall a consequence of the finite version of Krivine's theorem.
We include the argument since the constants in Section~\ref{realize}
depend on \(p\).

\begin{lemma}\label{finite}
Let \(1\le p\le\infty\) and let \((x_i)_i\) be a basic sequence.
Suppose there exist \(0<A\le B<\infty\) so that for every \(m\in\N\)
there is a block sequence \((y_i)_{i=1}^m\) of \((x_i)_i\) satisfying
\[
 A\norm{\laa}_p\le\Big\|\sum_{i=1}^m\la_i y_i\Big\|
                 \le B\norm{\laa}_p
\]
for all scalars \(\la_1,\ldots,\la_m\). Then \(\ell_p\) is finitely
block represented in \((x_i)_i\).
\end{lemma}

\begin{proof}
Fix \(k\ge2\) and choose \(\eta>0\) so that
\((1+\eta)^2\le1+1/k\). The basis constant of each sequence
\((y_i)_{i=1}^m\) is at most \(B/A\), by applying the upper
estimate to an initial segment and the lower one to the whole sum.
By the finite version of
Krivine's theorem due to Lemberg and Rosenthal \cite{L,R}
(see \cite[Theorem~0.1]{OS}), for \(m\) sufficiently large there
exist successive blocks \(v_1,\ldots,v_k\) of \((y_i)_{i=1}^m\)
and \(s_k\in[1,\infty]\) so that for all scalars \((\la_i)_{i=1}^k\),
\[
 \frac{1}{1+\eta}\norm{(\la_i)_i}_{s_k}
 \le\Big\|\sum_{i=1}^k\la_i v_i\Big\|
 \le(1+\eta)\norm{(\la_i)_i}_{s_k}.
\]
Set \(z_i=v_i/\norm{v_i}\) for \(i=1,\ldots,k\). Since
\((1+\eta)^{-1}\le\norm{v_i}\le1+\eta\), applying the above
inequalities to \((\la_i/\norm{v_i})_{i=1}^k\) we obtain
\[
 \frac{\norm{(\la_i)_i}_{s_k}}{1+1/k}
 \le\Big\|\sum_{i=1}^k\la_i z_i\Big\|
 \le(1+1/k)\norm{(\la_i)_i}_{s_k}.
\]
The coefficient vectors of the \(z_i\)'s relative to \((y_i)_{i=1}^m\)
have disjoint supports and their \(\ell_p\) norms belong to
\([1/B,1/A]\). It follows that
\[
 \frac AB k^{1/p}\le\Big\|\sum_{i=1}^k z_i\Big\|
                 \le\frac BA k^{1/p}.
\]
Comparing the two estimates on the sum gives
\[
 \left|\frac1{s_k}-\frac1p\right|
 \le \frac{\log((1+1/k)B/A)}{\log k}\longrightarrow0.
\]
When \(p=\infty\), the norm of
the sum of the disjoint coefficient vectors is their maximum,
and the same computation applies. For fixed \(n\le k\) the first \(n\)
of the \(z_i\)'s are \((1+1/k)^2n^{2|1/s_k-1/p|}\)-equivalent to
the unit vector basis of \(\ell_p^n\). Letting \(k\) tend to infinity
finishes the proof.
\end{proof}

We next give two observations concerning the coefficients of the
functionals used in the definition of the space \(X\).

\begin{notation}
For a finite sequence \(\rho=(\rho_q)_{q=1}^d\) in \([1,\infty]\)
let \(\D(\rho)\) be the set of all \(c=(c_q)_{q=1}^d\) satisfying
\begin{equation}\label{D}
 \max_{1\le q\le d}|c_q|\le1,\qquad
 \sum_{\{q:\rho_q>1\}} |c_q|^{\rho_q'}\le1.
\end{equation}
If \(\rho_q=t\) for all \(q\), \(\D(\rho)\) is the unit ball of
\(\ell_{t'}^d\). For \(I\subset\{1,\ldots,d\}\) let \(c|_I=(c_q)_{q\in I}\)
and define \(\rho|_I\) similarly. We use \(\frown\) for concatenation.
In particular, at a coordinate with \(\rho_q=1\) we impose
only the condition \(|c_q|\le1\), even when other exponents are
larger than \(1\).
\end{notation}

\begin{lemma}\label{coeff}
Let \(1\le t\le\infty\).
\begin{enumerate}
\item[\rm (i)] Suppose \(\rho_q\ge t\) for all \(q\) and
\(c\in\D(\rho)\). Then \(\norm{c}_{t'}\le1\). Moreover, if
\(I_1,\ldots,I_m\) are pairwise disjoint nonempty sets of indices,
there exist \(C_i\ge0\) and \(b^i\in\D(\rho|_{I_i})\) so that
\[
  c|_{I_i}=C_i b^i,\qquad \norm{(C_i)_{i=1}^m}_{t'}\le1.
\]
\item[\rm (ii)] Suppose all the terms of the finite sequences
\(\rho^1,\ldots,\rho^m\) are at most \(t\). If
\(b^i\in\D(\rho^i)\) and \(\norm{(\mu_i)_{i=1}^m}_{t'}\le1\), then
\[
 (\mu_1b^1)\frown\cdots\frown(\mu_mb^m)
      \in\D(\rho^1\frown\cdots\frown\rho^m).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), if \(t=1\) take \(C_i=1\) and \(b^i=c|_{I_i}\)
for every \(i\). If \(t>1\) then
\(\rho_q'\le t'<\infty\) for all \(q\), whence
\(\sum_q |c_q|^{t'}\le\sum_q |c_q|^{\rho_q'}\le1\). Set
\[
 C_i=\Big(\sum_{q\in I_i}|c_q|^{\rho_q'}\Big)^{1/t'}.
\]
Clearly \(\sum_i C_i^{t'}\le1\). If \(C_i>0\), then
\[
 \sum_{q\in I_i}\Big|\frac{c_q}{C_i}\Big|^{\rho_q'}
 \le C_i^{-t'}\sum_{q\in I_i}|c_q|^{\rho_q'}=1.
\]
Thus we may take \(b^i=c|_{I_i}/C_i\) if \(C_i>0\) and \(b^i=0\)
otherwise.

For (ii), all the coefficients have modulus at most one, which
suffices if \(t=1\). For \(t>1\), whenever \(\rho^i_q>1\) we have
\((\rho^i_q)'\ge t'\). Hence
\[
 \sum_{i=1}^m\sum_{\{q:\rho^i_q>1\}}
      |\mu_i b^i_q|^{(\rho^i_q)'}
 \le\sum_{i=1}^m|\mu_i|^{t'}
        \sum_{\{q:\rho^i_q>1\}}|b^i_q|^{(\rho^i_q)'}
 \le1.\qedhere
\]
\end{proof}

\section{The definition of the space \texorpdfstring{\(X\)}{X}.}\label{construction}

In this section we define the norming set of \(X\). We use the
method of saturation under constraints of Odell and Schlumprecht
\cite{OS,OS2}. For a related use of very fast growing sequences of averages see
Argyros, Beanland and Motakis \cite[Section~2]{ABM}. We recall the two growth conditions of
\cite[Section~3, p.~6]{BFM}.

\begin{notation}
Let \(D\subset c_{00}(\N)\setminus\{0\}\).
\begin{enumerate}
\item[(i)] A sequence \(f_1<\cdots<f_d\) in \(D\) is called
\emph{admissible} if \(d\le\min\supp f_1\).
\item[(ii)] Suppose each \(f_q\) in a sequence \((f_q)_q\) in \(D\)
has been assigned an integer \(s(f_q)\in\N\), called its \emph{size}.
We say that \((f_q)_q\) is \emph{very fast growing} if
\[
 (\max\supp f_{q-1})^2<\min\supp f_q,\qquad
 \max\supp f_{q-1}<s(f_q)
\]
for every \(q>1\).
\end{enumerate}
\end{notation}

Fix a finite or countably infinite set \(G\subset F\setminus\{p_2\}\)
dense in \(F\setminus\{p_2\}\) in the relative topology and a sequence \((r_j)_j\) in \(G\) in which each
element of \(G\) occurs infinitely often. Put \(\theta=1/16\),
\(w_j=2^{-j}\theta\) and \(m_0=L_0=1\). We choose a strictly
increasing sequence of finite exponents \((t_j)_j\) with
\(p_1<t_1\) and \(t_j\uparrow p_2\), and a strictly increasing
sequence of positive integers \((m_j)_j\) so that for every \(j\ge1\)
\begin{equation}\label{params}
 m_{j-1}^{1/t_j-1/p_2}\le2,\qquad
 L_j=w_jm_j^{1/t_j-1/p_2}\ge2^j L_{j-1}.
\end{equation}
Indeed, having chosen \(m_{j-1}\), choose \(t_j\) sufficiently
close to \(p_2\) that the first inequality holds and
\(0<1/t_j-1/p_2<1/j\). We also require \(t_j>t_{j-1}\), where
\(t_0=p_1\). Now choose \(m_j>m_{j-1}\) sufficiently large for
the second inequality. When \(p_2=\infty\) one simply chooses
\(t_j\) sufficiently large before choosing \(m_j\).

We define inductively an increasing sequence \((W_n)_{n=0}^\infty\)
of subsets of \(c_{00}(\N)\). Set \(W_0=\{\pm e_i^*:i\in\N\}\).
To the elements of \(W_0\) we assign neither an order nor a size.
Suppose that \(W_n\) has been defined. For each of the following
operations we take \(f_1<\cdots<f_d\) in \(W_n\), \(d\in\N\),
and omit any terms with coefficient zero.

\medskip\noindent
\textbf{Functionals of order-\(0\).} Let \(W_{n+1}^0\) consist of all
nonzero functionals of the form
\[
 f=\theta\sum_{q=1}^d c_q f_q,\qquad
              \norm{(c_q)_{q=1}^d}_{p_2'}\le1.
\]
If \(d\le l\) and \(c_q=l^{-1/p_2'}\) for \(1\le q\le d\), we call
\(f\) an average of order-\(0\) and assign to \(f\) the size \(s(f)=l\).

\medskip\noindent
\textbf{Functionals of order-\(1\).} For \(j\in\N\) let \(W^{1,j}_{n+1}\)
consist of all nonzero functionals of the form
\[
 f=w_j\sum_{q=1}^d c_q f_q,\qquad
             \norm{(c_q)_{q=1}^d}_{t_j'}\le1,
\]
where \(d\le m_j\) and \((f_q)_{q=1}^d\) is a very fast growing
sequence of averages of order-\(0\). We set \(s(f)=j\). In particular,
there is no admissibility condition on this sequence of averages.

\medskip\noindent
\textbf{Functionals of order-\(2\).} Let \(W^2_{n+1}\) consist of all
nonzero functionals of the form
\[
 f=\theta\sum_{q=1}^d c_q f_q,\qquad
          (c_q)_{q=1}^d\in\D\big((\rv{f_q})_{q=1}^d\big),
\]
where \((f_q)_{q=1}^d\) is an admissible and very fast growing
sequence of functionals of order-\(1\). We do not assign a size to
\(f\).

\medskip
We set
\[
 W_{n+1}=W_n\cup W^0_{n+1}\cup
          \Big(\bigcup_{j=1}^\infty W^{1,j}_{n+1}\Big)\cup W^2_{n+1},
 \qquad W=\bigcup_{n=0}^\infty W_n.
\]
A functional may have more than one representation. Whenever we refer
to its order, its size or its immediate successors we are fixing one
such representation, including those of its successors. More
precisely, retain the finite tree of each construction, with the
coordinate functionals at its terminal nodes. Membership in \(W_n\)
with this representation means that the height is at most \(n\).
In particular, finitely many specified representations occur together
in some \(W_n\).

Let \(\A_l\) be the set of averages of order-\(0\) of size \(l\)
and let \(\B_j\) be the set of functionals of order-\(1\) of size
\(j\). For \(x\in c_{00}(\N)\) put
\[
 \norm{x}=\sup_{f\in W}|f(x)|,\quad
 \norm{x}_{0,l}=\sup_{f\in\A_l}|f(x)|,\quad
 \norm{x}_{1,j}=\sup_{f\in\B_j}|f(x)|.
\]
We denote by \(X\) the completion of \(c_{00}(\N)\) under \(\norm{\cdot}\).

\begin{remark}\label{restriction}
As in \cite[Remark~3.2]{BFM}, for \(f\in W\) and \(E\subset\N\)
we have
\[
         f|_E\ne0\quad\Longrightarrow\quad f|_E\in W.
\]
Moreover, the nonzero restriction has a representation with
the same order and the same size whenever these are defined.
Indeed, restrict the terminal nodes to \(E\), omit the zero
restrictions and proceed by induction up the tree. An average of
size \(l\) retains its coefficient \(l^{-1/p_2'}\) even when fewer
than \(l\) terms remain. The number of successors can only decrease.
A surviving successor ends no later than it did before restriction,
and begins no earlier. If intermediate successors disappear, the
preceding survivor ends no later than the original predecessor.
Thus both inequalities for very fast growth and the admissibility
condition persist. An order-\(1\) successor keeps its size \(j\),
hence its exponent \(r_j\) in the next operation, and \eqref{D}
is preserved under deletion of coordinates.

Changes of signs at the terminal nodes show that \(W\) is closed
under coordinatewise changes of signs. Since successors have disjoint
supports, induction gives \(\norm{f}_\infty\le1\) for \(f\in W\).
Consequently \(\norm{x}_\infty\le\norm{x}\le\norm{x}_1\)
and the unit vector basis of \(c_{00}(\N)\) is a normalized
\(1\)-unconditional basis for \(X\).
\end{remark}

\begin{remark}\label{dual}
Let \(f_1<\cdots<f_d\) be in \(W\). By the definition of order-\(0\),
\[
 \theta\norm{(f_q(x))_{q=1}^d}_{p_2}\le\norm{x}.
\]
If \((f_q)_{q=1}^d\) is admissible and very fast growing, each
\(f_q\) is of order-\(1\), and \(\rv{f_q}\le t\) for all \(q\), then
\begin{equation}\label{lower}
 \theta\norm{(f_q(x))_{q=1}^d}_t\le\norm{x}.
\end{equation}
In fact by Lemma~\ref{coeff}(ii), applied to sequences of length one,
the unit ball of \(\ell_{t'}^d\) is contained in
\(\D((\rv{f_q})_{q=1}^d)\). We shall also use the fact that a
nonempty subsequence of the immediate successors of a functional
can be used in the same operation with any coefficients, not all
zero, satisfying the corresponding condition. Throughout the paper
we take an empty sum to be zero. In this case the estimates for the
sum hold trivially, although \(0\notin W\).
\end{remark}

\section{Basic norm evaluations on block sequences of \texorpdfstring{\(X\)}{X}.}\label{basic}

We first give the version of \cite[Lemma~4.1]{BFM} which we shall
need. The only additional point is that the immediate successors of
a functional of order-\(2\) need not have the same exponent associated
with them.

\begin{notation}
Let \(x_1<\cdots<x_m\) be a finite block sequence and let
\(f=\eta\sum_{q=1}^d c_q f_q\) be a functional of order-\(0\),
\(1\) or \(2\). We write \(\rho=(\rho_q)_{q=1}^d\), where
\[
 (\eta,\rho_q)=
 \begin{cases}
  (\theta,p_2)&\text{if \(f\) is of order-\(0\)},\\
  (w_j,t_j)&\text{if \(f\) is of order-\(1\) and size \(j\)},\\
  (\theta,\rv{f_q})&\text{if \(f\) is of order-\(2\)}.
 \end{cases}
\]
In all three cases \((c_q)_q\in\D(\rho)\). We set
\begin{align*}
 E_q&=\{i:\ran f_q\cap\ran x_i\ne\varnothing\},\\
 A_1&=\{q:\# E_q\le1\},\qquad A_2=\{1,\ldots,d\}\setminus A_1,\\
 A_1^i&=\{q:E_q=\{i\}\},\qquad B=\{i:A_1^i\ne\varnothing\}.
\end{align*}
For scalars \(\la=\laa\) and \(E\subset\{1,\ldots,m\}\) we write
\[
 x(\la)=\sum_{i=1}^m\la_i x_i,\qquad
 x_E(\la)=\sum_{i\in E}\la_i x_i,\qquad
 K_u=\sup_{\norm{\la}_u\le1}\norm{x(\la)}.
\]
Here \(K_u\) refers to the given finite sequence \(x_1,\ldots,x_m\).
Notice that \(K_u\le\sum_{i=1}^m\norm{x_i}<\infty\). Thus, if
\(K_u\le A+cK_u\) for some \(0\le c<1\), we obtain
\(K_u\le A/(1-c)\).
\end{notation}

\begin{lemma}\label{eval}
With the above notation assume that \(1\le t\le\rho_q\) for all
\(q\). There are \(C_i\ge0\), \(i\in B\), with
\(\norm{(C_i)_{i\in B}}_{t'}\le1\), and functionals \(g_i\) of the
same order as \(f\), of size \(j\) if \(f\) is of order-\(1\) and
size \(j\), so that
\begin{equation}\label{split}
 \begin{split}
 |f(x(\la))|&\le\sum_{i\in B} C_i|\la_i|\,|g_i(x_i)|\\
 &\quad+\eta\sum_{q\in A_2}|c_q|\,|f_q(x_{E_q}(\la))|.
 \end{split}
\end{equation}
Moreover, for each \(i\) there are at most two \(q\in A_2\) so that
\(i\in E_q\), and \(\#A_2\le m-1\).
\end{lemma}

\begin{proof}
Apply Lemma~\ref{coeff}(i) to the sets \(A_1^i\), \(i\in B\), and
write \(c|_{A_1^i}=C_i b^i\). As zero coefficients have been omitted,
\(C_i>0\). Set \(g_i=\eta\sum_{q\in A_1^i} b^i_q f_q\). By the
definition of \(W\) these functionals have the stated properties.
In the case of order-\(0\), even if \(f\) is an average, the
\(g_i\)'s need only be functionals of order-\(0\).
Separating the terms in \(A_1\) and \(A_2\) gives \eqref{split}.

We recall the interval observation of \cite[Lemma~4.1]{BFM}.
If \(q<q'\) are in \(A_2\), then
\(\max E_q\le\min E_{q'}\), by successiveness of both families
of ranges. Also \(\min E_q<\max E_q\) for \(q\in A_2\).
It follows that at most two of the \(E_q\)'s, \(q\in A_2\), contain
a given \(i\). Moreover, if \(A_2\ne\varnothing\),
\[
 \#A_2\le \sum_{q\in A_2}(\max E_q-\min E_q)\le m-1 .
\]
\end{proof}

Put \(D_i=\norm{x_i}\). If \(f\) is of order-\(1\) and size \(j\)
we may instead take \(D_i=\norm{x_i}_{1,j}\). By H\"older's
inequality and Lemma~\ref{coeff}(i), \eqref{split} gives
\begin{equation}\label{holder}
 |f(x(\la))|\le\norm{(\la_iD_i)_i}_t+
             \eta\bn{(\norm{x_{E_q}(\la)})_{q\in A_2}}_t.
\end{equation}
Also for any \(1\le u\le\infty\) we have
\begin{equation}\label{overlap}
 \bn{(\norm{x_{E_q}(\la)})_{q\in A_2}}_u
 \le K_u\bn{(\norm{\la|_{E_q}}_u)_{q\in A_2}}_u
 \le 2^{1/u}K_u\norm{\la}_u.
\end{equation}
Comparing the norms in dimensions at most \(m\), we obtain
\begin{equation}\label{key}
 |f(x(\la))|\le
 (\max_i D_i+2\eta K_u)m^{(1/t-1/u)_+}\norm{\la}_u,
\end{equation}
where \(a_+=\max\{a,0\}\). In particular, if \(f\) is of order-\(2\)
and \(I=\{q:\rv{f_q}\ge t\}\), then \eqref{holder} and \eqref{key}
apply to \(\theta\sum_{q\in I}c_q f_q\). Indeed, if \(I\ne\varnothing\)
this is a functional of order-\(2\) and the sets \(E_q\), \(q\in I\),
are unchanged by passing to this subsequence.

We obtain the estimates of \cite[Proposition~4.2]{BFM} with
\(p_2=\max F\) in place of \(p_{\xi_0}\).

\begin{prop}\label{universal}
Let \(x_1<\cdots<x_m\) be a normalized block sequence in \(X\).
For any scalars \(\la_1,\ldots,\la_m\) we have
\[
 \theta\norm{\laa}_{p_2}\le\Big\|\sum_{i=1}^m\la_i x_i\Big\|
                        \le2\norm{\laa}_{p_1}.
\]
\end{prop}
\begin{proof}
For \(\eps>0\) choose \(f_i\in W\) with
\(\supp f_i\subset\ran x_i\) and \(f_i(x_i)>1-\eps\).
Remark~\ref{dual} gives the lower estimate on letting \(\eps\) tend
to zero. For the upper estimate take \(t=u=p_1\) in \eqref{key}.
Since the coordinate functionals have modulus at most one on
\(x(\la)\) when \(\norm{\la}_{p_1}\le1\), taking the supremum gives
\(K_{p_1}\le1+2\theta K_{p_1}\). This proves the proposition.
\end{proof}

The proof of (i) below is the calculation for averages in
\cite[Lemma~6.1]{BFM}, with arbitrary scalars. For (ii) we use the
fact that only the first average meeting the blocks can have small
size.

\begin{lemma}\label{large}
Let \(x_1<\cdots<x_m\) be a block sequence with \(\norm{x_i}\le D\).
For every \(\la=\laa\) the following hold.
\begin{enumerate}
\item[\rm (i)] If \(l\ge m\), then \(\norm{x(\la)}_{0,l}\le
 2D\norm{\la}_{p_2}\).
\item[\rm (ii)] If \(m\le\min\supp x_1\), then for every \(j\in\N\)
\begin{equation}\label{Bbound}
 \norm{x(\la)}_{1,j}\le w_j\norm{x(\la)}+20DL_j\norm{\la}_{p_2}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) let \(f\in\A_l\). In \eqref{split} the first term is at
most \(D\norm{\la}_{p_2}\). The second is at most
\[
 \frac{\theta}{l^{1/p_2'}}\sum_{q\in A_2}\norm{x_{E_q}(\la)}
 \le\frac{2\theta D}{l^{1/p_2'}}\sum_{i=1}^m|\la_i|
 \le2\theta D\Big(\frac ml\Big)^{1/p_2'}\norm{\la}_{p_2}.
\]
This proves (i).

For (ii) take \(f=w_j\sum_{q=1}^d c_q f_q\in\B_j\) and let
\(q_0=\min\{q:E_q\ne\varnothing\}\). We may assume that \(q_0\)
exists. The contribution of \(f_{q_0}\) is at most
\(w_j\norm{x(\la)}\). If \(q>q_0\), then
\[
 s(f_q)>\max\supp f_{q_0}\ge\min\supp x_1\ge m.
\]
For \(q\in A_2\), \(q>q_0\), apply (i) to \((x_i)_{i\in E_q}\).
It follows that
\begin{align*}
 \bn{(f_q(x(\la)))_{q\in A_2,\ q>q_0}}_{p_2}
 &\le2D\bn{(\norm{\la|_{E_q}}_{p_2})_{q\in A_2}}_{p_2}\\
 &\le4D\norm{\la}_{p_2}.
\end{align*}
For \(i\in B\), by the operation of order-\(0\),
\(\norm{(f_q(x_i))_{q\in A_1^i}}_{p_2}\le D/\theta\).
The sets \(A_1^i\) are disjoint and
\(f_q(x(\la))=\la_i f_q(x_i)\) for \(q\in A_1^i\).
Taking the \(\ell_{p_2}\) sum over \(i\) (the maximum for
\(p_2=\infty\)) and adding the preceding estimate gives
\[
 \bn{(f_q(x(\la)))_{q>q_0}}_{p_2}
       \le(4+1/\theta)D\norm{\la}_{p_2}.
\]
There are at most \(m_j\) terms. Thus their contribution to
\(|f(x(\la))|\) is at most
\(20Dw_jm_j^{1/t_j-1/p_2}\norm{\la}_{p_2}\), as desired.
\end{proof}

\section{The action of functionals of order-\texorpdfstring{\(2\)}{2}.}\label{selection}

Let \((x_i)_i\) be a bounded block sequence and \(H\subset F\).
We will be interested in the following condition.
\begin{equation}\label{vanish}
 \lim_{n\to\infty}\sup\{\norm{x_i}_{1,j}:i,j\ge n,\ r_j\in H\}=0.
\end{equation}
Here and below the supremum of an empty set of nonnegative numbers
is taken to be zero. Compare \eqref{vanish} with \cite[Proposition~5.3(ii)]{BFM}.
There the functionals are selected by an upper bound on their
order. Here we select the sizes \(j\) for which \(r_j\in H\). In the next lemma we estimate the part of a
functional of order-\(2\) corresponding to \(H\). The proof uses the
selection in the proof of \cite[Lemma~5.5, (6)]{BFM}. Notice
that \eqref{vanish} is a uniform condition on all sizes whose
associated exponents belong to \(H\). Pointwise convergence for
each of these exponents would not suffice for this argument.

\begin{lemma}\label{select}
Suppose \(\norm{x_i}\le D\) for all \(i\) and \eqref{vanish} holds.
For every \(m\in\N\) there is a subsequence \(x_{i_1}<\cdots<x_{i_m}\)
in any prescribed tail so that for every functional
\(f=\theta\sum_{q=1}^d c_q f_q\) of order-\(2\), if
\(I=\{q:\rv{f_q}\in H\}\) and \(x=\sum_{k=1}^m\la_k x_{i_k}\), then
\begin{equation}\label{selected}
 \Big|\theta\sum_{q\in I} c_q f_q(x)\Big|
 \le\theta\norm{x}+(D+1)\norm{(\la_k)_{k=1}^m}_\infty .
\end{equation}
\end{lemma}

\begin{proof}
Choose \(n\) so that \(\norm{x_i}_{1,j}\le1/m\) if \(i,j\ge n\)
and \(r_j\in H\). Choose \(i_1>n\) in the prescribed tail with
\(\min\supp x_{i_1}>n\). Having chosen \(i_{k-1}\), let
\(P=\max\supp x_{i_{k-1}}\). By \eqref{vanish} take \(n_k\) so
that \(\norm{x_i}_{1,j}\le1/(mP)\) for \(i,j\ge n_k\) and
\(r_j\in H\). Take \(i_k>i_{k-1}\) with \(i_k,\min\supp x_{i_k}\ge n_k\).
Thus for \(2\le k\le m\),
\begin{equation}\label{small}
 \norm{x_{i_k}}_{1,j}\le\frac{1}{m\max\supp x_{i_{k-1}}}
 \quad\text{if }j\ge\min\supp x_{i_k},\ r_j\in H.
\end{equation}

Pass to the subsequence of the \(f_q\)'s indexed by \(I\) and
relabel. If \(I\) is empty there is nothing to prove. Otherwise
the new sequence is still admissible and very fast growing, as
observed in Remark~\ref{restriction}. Its coefficients satisfy
\eqref{D}. We may therefore
assume that \(I=\{1,\ldots,d\}\). Let \(q_0\)
be the first \(q\) so that \(\ran f_q\) meets the range of some
\(x_{i_k}\) and let \(k_0\) be the first such \(k\) for \(q_0\).
If no such \(q\) exists there is nothing to show. The contribution
of \(f_{q_0}\) is at most \(\theta\norm{x}\). For \(q>q_0\), the
\(f_q\)'s vanish on \(x_{i_k}\) for \(k<k_0\), and
\[
 \Big|\theta\sum_{q>q_0} c_q f_q(\la_{k_0}x_{i_{k_0}})\Big|
 \le D|\la_{k_0}|
\]
by deletion of terms in the operation of order-\(2\).

Fix \(k>k_0\) and consider the \(q>q_0\) for which \(\ran f_q\)
meets \(\ran x_{i_k}\). The first of these functionals, if any,
has size greater than \(\max\supp f_{q_0}>n\), and hence takes
absolute value at most \(1/m\) on \(x_{i_k}\). All subsequent
ones have size greater than \(\min\supp x_{i_k}\). By admissibility
\[
 d\le\min\supp f_1\le\max\supp x_{i_{k_0}}\le\max\supp x_{i_{k-1}}.
\]
Writing \(P=\max\supp x_{i_{k-1}}\), it follows from \eqref{small} that
\[
 \sum_{q>q_0}|f_q(x_{i_k})|\le\frac1m+\frac{d}{mP}\le\frac2m .
\]
Summing over \(k>k_0\) and using \(|c_q|\le1\) gives a bound of
\(2\theta\norm{(\la_k)_k}_\infty\) for the remaining terms. As
\(2\theta\le1\), this proves \eqref{selected}.
\end{proof}

\begin{lemma}\label{smooth}
Suppose \((x_i)_i\) is a normalized block sequence satisfying
\begin{equation}\label{both}
 \lim_{n\to\infty}\sup_{i,l\ge n}\norm{x_i}_{0,l}
 =\lim_{n\to\infty}\sup_{i,j\ge n}\norm{x_i}_{1,j}=0.
\end{equation}
For every \(m\in\N\) and \(0<\eps\le1\) we can choose \(m\) terms
\(z_1<\cdots<z_m\) of this sequence in any tail so that, for
\(z=\sum_{i=1}^m\la_i z_i\),
\begin{equation}\label{qest}
 \norm{z}\le4\norm{\laa}_{p_2},\qquad
 \norm{z}_{1,j}\le(16w_j+2\eps)\norm{\laa}_{p_2}
 \quad(j\in\N).
\end{equation}
\end{lemma}

\begin{proof}
Choose \(J\) so that \(m^{1/t_j-1/p_2}\le2\) for \(j>J\) and
\(\norm{x_i}_{1,j}\le\eps\) for \(i,j>J\). Now that \(J\) is
fixed, take \(n>J\) so that
\[
       \norm{x_i}_{0,l}\le\frac{\eps}{m m_J}
                   \quad\text{for all }i,l\ge n.
\]
Apply Lemma~\ref{select} with \(H=F\) to choose the \(z_i\)'s
from \((x_i)_{i\ge n}\) with \(\min\supp z_1>n\).

Let \(K=K_{p_2}\) for \(z_1,\ldots,z_m\) and assume
\(\norm{\laa}_{p_2}\le1\). If \(j>J\), applying \eqref{key} with
\(D_i=\norm{z_i}_{1,j}\), \(t=t_j\) and \(u=p_2\), we have
\[
                    \norm{z}_{1,j}\le2\eps+4w_jK.
\]
Let \(j\le J\) and \(f=w_j\sum_{q=1}^d c_q f_q\in\B_j\). The first
\(f_q\) whose range meets the range of some \(z_i\) contributes at
most \(w_j K\). Every subsequent \(f_q\) has size greater than
\(n\), so that \(|f_q(z)|\le\sum_{i=1}^m|f_q(z_i)|\le\eps/m_J\).
Since \(d\le m_j\le m_J\), we obtain
\[
                    \norm{z}_{1,j}\le w_j K+\eps.
\]
For order-\(0\) we have the bound \(1+2\theta K\) by \eqref{key},
and for order-\(2\) the bound \(2+\theta K\) by \eqref{selected}.
The coordinate functionals take absolute value at most one on \(z\).
Taking the supremum gives \(K\le2+4\theta K\), whence \(K\le4\).
The estimates for \(\norm{z}_{1,j}\) now yield \eqref{qest}.
\end{proof}

\section{Finite block representability of \texorpdfstring{\(\ell_{p_2}\)}{ell-p2}.}\label{largest}

The purpose of this section is twofold. We show that \(\ell_{p_2}\)
is finitely block represented in every block subspace of \(X\).
We also find in every such subspace a block sequence on which very
fast growing averages of order-\(0\) have large evaluations, while
the functionals of order-\(1\) satisfy the estimate in (ii) below.

\begin{prop}\label{maxp}
Let \(Y\) be a block subspace of \(X\). Then \(\ell_{p_2}\) is
finitely block represented in \(Y\). Moreover, there exist a block
sequence \((u_i)_i\) in \(Y\) and a very fast growing sequence
\((f_i)_i\) of averages of order-\(0\) so that
\begin{enumerate}
\item[\rm (i)] \(\norm{u_i}\le4\), \(\supp f_i\subset\ran u_i\) and
\(f_i(u_i)>\theta/2\) for all \(i\).
\item[\rm (ii)] For every \(1\le R<p_2\),
\begin{equation}\label{below}
 \lim_{n\to\infty}\sup\{\norm{u_i}_{1,j}:i,j\ge n,\ r_j\le R\}=0.
\end{equation}
\end{enumerate}
\end{prop}

\begin{proof}
For \(1<u<p_2\) and a tail \(Z\) of \(Y\) let \(T_u(Z)\) be the
supremum of the numbers
\[
                    \frac{1}{m^{1/u}}\Big\|\sum_{k=1}^m y_k\Big\|,
\]
where \(m\in\N\) and \(y_1<\cdots<y_m\) are normalized blocks in
\(Z\). We distinguish two cases.
In the first we construct vectors satisfying both limits in
\eqref{both}. In the second, a failure of \eqref{below} would itself
produce arbitrarily large values of \(T_u\) on every tail, for some
fixed \(u<p_2\).

\medskip\noindent
\emph{Case 1.} There is a \(1<u<p_2\) so that \(T_u(Z)=\infty\)
for every tail \(Z\) of \(Y\).

We claim that there is a normalized block sequence \((x_i)_i\)
in \(Y\) satisfying \eqref{both}. Fix \(i\in\N\). In a tail after
the preceding choices take a finite normalized block sequence for
which the above quotient is greater than \(i\). Among all nonempty
subsets of this finite sequence take one for which the quotient is
maximal, and relabel the corresponding vectors \(y_1<\cdots<y_m\).
Put
\[
      P=\Big\|\sum_{k=1}^m y_k\Big\|,\qquad
      x_i=\frac1P\sum_{k=1}^m y_k.
\]
Then \(P>i m^{1/u}\). For a nonempty subset \(E\) of the
remaining indices, the quotient for \(E\) is at most \(P/m^{1/u}\).
Consequently, for every
\(E\subset\{1,\ldots,m\}\),
\begin{equation}\label{parts}
             \Big\|\frac1P\sum_{k\in E} y_k\Big\|
                  \le\Big(\frac{\#E}{m}\Big)^{1/u}.
\end{equation}
We will show that
\begin{align}
 \norm{x_i}_{0,l}&\le \frac1i+2\theta l^{1/p_2-1/u}
                           &&(l\in\N),\label{Anull}\\
 \norm{x_i}_{1,j}&\le \frac1i+2w_j
                           &&(t_j\ge u).\label{Bnull}
\end{align}

Let \(f=\theta l^{-1/p_2'}\sum_{q=1}^d f_q\in\A_l\).
Apply Lemma~\ref{eval} to the sequence \(y_1,\ldots,y_m\) with
all coefficients \(1/P\). The first term of \eqref{split} is
bounded by \(m^{1/p_2}/P<1/i\). By \eqref{parts} the second is at most
\begin{align*}
 \frac{\theta}{l^{1/p_2'}}\sum_{q\in A_2}
                   \Big(\frac{\#E_q}{m}\Big)^{1/u}
 &\le\frac{\theta l^{1-1/u}}{l^{1/p_2'}}
             \Big(\sum_{q\in A_2}\frac{\#E_q}{m}\Big)^{1/u}\\
 &\le 2\theta l^{1/p_2-1/u},
\end{align*}
since \(\#A_2\le d\le l\) and each \(k\) belongs to at most two
of the sets \(E_q\), \(q\in A_2\). This proves \eqref{Anull}.
For \(f\in\B_j\) with \(t_j\ge u\), \eqref{holder} and
\eqref{parts} give
\[
 |f(x_i)|\le\frac{m^{1/t_j}}P+
    w_j\bn{\Big(\Big(\frac{\#E_q}{m}\Big)^{1/u}\Big)_{q\in A_2}}_{t_j}
 \le\frac1i+2^{1/u}w_j.
\]
In the last inequality we used the fact that the \(\ell_{t_j}\) norm
is bounded by the \(\ell_u\) norm. This proves \eqref{Bnull}.

Notice that \(u\) was fixed before any of the \(x_i\)'s were chosen.
Consequently \(t_j\ge u\) for all \(j\) beyond an index independent
of \(i\). Since \(1/p_2-1/u<0\) and \(w_j\to0\), \eqref{Anull}
and \eqref{Bnull} give \eqref{both}. This proves the claim.
By Lemma~\ref{smooth} and Proposition~\ref{universal}, for each \(m\)
there are \(m\) terms of \((x_i)_i\) satisfying the hypothesis of
Lemma~\ref{finite} with \(p=p_2\), \(A=\theta\) and \(B=4\).
It follows that \(p_2\in\K(Y)\).

To obtain (i) and (ii), fix a sequence \(0<\eps_i\le1\) tending
to zero. Assuming \(u_1,\ldots,u_{i-1}\) chosen, set
\(P_{i-1}=\max\supp u_{i-1}\) if \(i>1\) and \(P_0=0\).
Choose an integer \(k_i>P_{i-1}\). Apply Lemma~\ref{smooth} with
\(m=k_i\) and \(\eps=\eps_i\) in a tail after \(P_{i-1}^2\),
obtaining \(z_1<\cdots<z_{k_i}\). Choose \(g_h\in W\) with
\(\supp g_h\subset\ran z_h\) and \(g_h(z_h)>1/2\). Put
\begin{equation}\label{average}
 u_i=\frac1{k_i^{1/p_2}}\sum_{h=1}^{k_i}z_h,\qquad
 f_i=\frac{\theta}{k_i^{1/p_2'}}\sum_{h=1}^{k_i}g_h.
\end{equation}
By \eqref{qest} we have \(\norm{u_i}\le4\) and
\(\norm{u_i}_{1,j}\le16w_j+2\eps_i\) for every \(j\). Moreover,
\(s(f_i)=k_i\) and \(f_i(u_i)>\theta/2\). The choices of \(k_i\)
and of the tail give very fast growth, since
\(\max\supp f_{i-1}\le P_{i-1}<k_i=s(f_i)\) and
\(\min\supp f_i>P_{i-1}^2\) for \(i>1\). Thus in this case
\eqref{below} holds even if the condition \(r_j\le R\) is omitted.

\medskip\noindent
\emph{Case 2.} For every \(1<u<p_2\) there is a tail \(Z\) of
\(Y\) with \(T_u(Z)<\infty\).

By Krivine's theorem and Proposition~\ref{universal}, \(\K(Y)\)
is a nonempty subset of \([p_1,p_2]\). Indeed for \(p\in\K(Y)\),
using normalized blocks with two-sided factor at most \(2\) and
summing \(m\) of them gives
\[
    (\theta/2)m^{1/p_2}\le m^{1/p}\le 4m^{1/p_1}
    \quad(m\in\N).
\]
If \(p\in\K(Y)\) and \(p<p_2\),
choose \(p<u<p_2\) and then a tail \(Z\) with \(T_u(Z)<\infty\).
Since \(p\in\K(Z)\), taking normalized finite representations in
\(Z\) yields \(T_u(Z)\ge m^{1/p-1/u}/2\) for every \(m\), a
contradiction. Hence \(p_2\in\K(Y)\).

We claim that in this case \eqref{below} holds for every bounded
block sequence \((u_i)_i\) in \(Y\). Assume otherwise. For some
\(R<p_2\) and \(\delta>0\), for every \(n\) there exist \(i,j\ge n\)
and \(g\in\B_j\) with \(r_j\le R\) and \(g(u_i)>\delta\).
By Remark~\ref{restriction} we can assume \(\supp g\subset\ran u_i\).
Choose successively \(i_k,j_k,g_k\) in this fashion. After the
\(k\)-th choice take \(n\) so large that \(n>i_k\),
\(n>\max\supp u_{i_k}\) and
\(\min\supp u_n>(\max\supp u_{i_k})^2\). Thus \((g_k)_k\) is very
fast growing and \(\rv{g_k}\le R\).

Fix \(R<u<p_2\) and a tail \(Z\) with \(T_u(Z)<\infty\). Set
\(D=\sup_i\norm{u_i}\). For any \(m\in\N\) take \(m\) successive
pairs so far out that \(u_{i_k}\in Z\) for each pair and the
corresponding \(g_k\)'s are admissible. Let \(y_1,\ldots,y_m\)
be the corresponding \(u_{i_k}\)'s divided by their norms. By
\eqref{lower} with \(t=R\),
\[
       T_u(Z)m^{1/u}\ge\Big\|\sum_{h=1}^m y_h\Big\|
                   \ge\frac{\theta\delta}D m^{1/R}.
\]
This is impossible for large \(m\), proving the claim.

Finally, since \(p_2\in\K(Y)\), in each prescribed tail we may
choose \(k_i\) normalized successive blocks \(z_1,\ldots,z_{k_i}\)
with \(\norm{\sum_{h=1}^{k_i} z_h}\le2 k_i^{1/p_2}\).
Choose \(k_i\), the tail and \(g_h\) as in Case~1 and use
\eqref{average}. This gives (i), and the claim gives (ii).
\end{proof}

\section{Finite block representability of \texorpdfstring{\(\ell_p\) for \(p\in F\)}{ell-p for p in F}.}\label{realize}

We next use Proposition~\ref{maxp} to find in every block subspace
a vector on which a functional of order-\(1\) of a given size \(j\)
takes a large value. It is important that the estimate we obtain for
the action of the functionals of order-\(1\) of sizes different from
\(j\) be independent of the numbers \(r_l\).

\begin{prop}\label{pairs}
Let \(Y\) be a block subspace of \(X\) and \(j\in\N\). In any tail of
\(Y\) there exist a vector \(y_j\) and a functional \(g_j\in\B_j\)
satisfying the following.
\begin{enumerate}
\item[\rm (i)] \(\norm{y_j}\le128\), \(\supp g_j\subset\ran y_j\)
and \(g_j(y_j)>\theta/2\).
\item[\rm (ii)] For every \(l\ne j\),
\begin{equation}\label{off}
             \norm{y_j}_{1,l}\le512 w_l+80\,\frac{L_{j-1}}{L_j}.
\end{equation}
\end{enumerate}
\end{prop}

\begin{proof}
Let \((u_i)_i\) and \((f_i)_i\) be as in Proposition~\ref{maxp}.
Set \(m=m_j\) and \(H=F\cap[1,t_{j+1}]\). Since \(t_{j+1}<p_2\),
Proposition~\ref{maxp}(ii) gives \eqref{vanish} for \((u_i)_i\)
and this \(H\). Here \(j\), and hence \(m\) and \(t_{j+1}\),
are fixed before making the selection. No uniformity in
\(R\uparrow p_2\) is being asserted in \eqref{below}.
Apply Lemma~\ref{select} and choose \(m\) terms
\(x_1<\cdots<x_m\) of \((u_i)_i\) in the prescribed tail with
\(m\le\min\supp x_1\). Denote the corresponding averages by
\(h_1<\cdots<h_m\). They are very fast growing and
\(h_i(x_i)>\theta/2\).

Let \(K=K_{p_2}\) for this finite sequence. We claim that
\begin{equation}\label{Kj}
                         K\le128 L_j.
\end{equation}
Fix \(\la=\laa\) with \(\norm{\la}_{p_2}\le1\) and set
\(x=\sum_{i=1}^m\la_i x_i\). We estimate \(|f(x)|\) for \(f\in W\).
For \(f\in W_0\) we have \(|f(x)|\le4\), and for \(f\) of order-\(0\)
we have \(|f(x)|\le4+2\theta K\) by \eqref{key}.

For the functionals of order-\(1\) we have
\begin{equation}\label{two}
 \norm{x}_{1,l}\le
    \begin{cases}
       w_l K+80 L_l &\text{if }l\le j,\\
       8+4w_l K &\text{if }l>j.
    \end{cases}
\end{equation}
Indeed, the first inequality is \eqref{Bbound} with \(D=4\). If
\(l>j\), then by \eqref{params}
\[
 m^{1/t_l-1/p_2}\le m_j^{1/t_{j+1}-1/p_2}\le2.
\]
Thus the second inequality follows from \eqref{key} with \(t=t_l\)
and \(u=p_2\).

Let \(f=\theta\sum_{q=1}^d c_q f_q\) be of order-\(2\). Put
\[
 I_1=\{q:\rv{f_q}\le t_{j+1}\},\qquad I_2=\{1,\ldots,d\}\setminus I_1.
\]
By the choice of \(x_1,\ldots,x_m\) in Lemma~\ref{select} we have
\[
             \Big|\theta\sum_{q\in I_1}c_q f_q(x)\Big|\le5+\theta K.
\]
For the terms in \(I_2\) use \eqref{key} with \(t=t_{j+1}\) and
\(u=p_2\). We obtain
\[
 \Big|\theta\sum_{q\in I_2}c_q f_q(x)\Big|
 \le(4+2\theta K)m^{1/t_{j+1}-1/p_2}\le8+4\theta K.
\]
Consequently \(|f(x)|\le13+5\theta K\). Since \(L_j\ge1\) and
\(L_l\le L_j\) for \(l\le j\), taking the supremum over \(f\)
and then over \(\la\) gives
\[
              K\le80L_j+5\theta K.
\]
As \(80/(1-5\theta)=1280/11<128\), this proves \eqref{Kj}.

We now set
\begin{equation}\label{pair}
 y_j=\frac{1}{L_jm^{1/p_2}}\sum_{i=1}^m x_i,\qquad
 g_j=\frac{w_j}{m^{1/t_j'}}\sum_{i=1}^m h_i .
\end{equation}
By \eqref{Kj}, \(\norm{y_j}\le128\). Since \(m=m_j\), \(g_j\)
belongs to \(\B_j\), and since \(\supp h_i\subset\ran x_i\),
\[
 g_j(y_j)>\frac{\theta}{2}\frac{w_jm^{1/t_j-1/p_2}}{L_j}
          =\frac\theta2.
\]
This proves (i). Taking \(\la_i=m^{-1/p_2}\) in \eqref{two} and
dividing by \(L_j\) yields
\[
 \norm{y_j}_{1,l}\le
 \begin{cases}
  128 w_l+80L_l/L_j &\text{if }l<j,\\
  512 w_l+8/L_j &\text{if }l>j.
 \end{cases}
\]
As \(L_{j-1}\ge1\), this gives (ii).
\end{proof}

Notice that Case~2 in the proof of Proposition~\ref{maxp} can
now be ruled out. Indeed, fix \(r\in G\). For increasing \(j_i\)
with \(r_{j_i}=r\), apply Proposition~\ref{pairs}(i) in successive
tails of \(Y\). The resulting bounded block sequence satisfies
\(\norm{y_{j_i}}_{1,j_i}>\theta/2\) for every \(i\). This contradicts
the conclusion of Case~2 that \eqref{below} holds for \emph{every}
bounded block sequence in \(Y\), with \(R=r\). For the proof of
Proposition~\ref{pairs} we needed \eqref{below} only for the
particular sequence obtained in Proposition~\ref{maxp}.

In \cite[Theorem~6.8]{BFM} the inclusion \(F\subseteq\K(Y)\)
was obtained by exhibiting \(\ell_p\) spreading models for a dense
set of \(p\)'s in \(F\). Here we deduce the inclusion directly
from the estimates of Proposition~\ref{pairs} and the result of
Section~\ref{largest}.

\begin{prop}\label{inclusion}
For every block subspace \(Y\) of \(X\) and every \(p\in F\),
\(\ell_p\) is finitely block represented in \(Y\).
\end{prop}

\begin{proof}
By Proposition~\ref{maxp} and the closedness of \(\K(Y)\) it
suffices to consider \(p\in G\). Choose an increasing sequence
\((j_i)_i\) with \(r_{j_i}=p\) and pairs \((y_{j_i},g_{j_i})\) as
in Proposition~\ref{pairs}. After the \(i\)-th choice take
\[
j_{i+1}>\max\{j_i,\max\supp y_{j_i}\},\qquad
    \min\supp y_{j_{i+1}}>(\max\supp y_{j_i})^2.
\]
This is possible since \(p\) occurs infinitely often among the
\(r_j\)'s and Proposition~\ref{pairs} applies in every tail. Thus
\((g_{j_i})_i\) is very fast growing.

Set \(H=F\cap[1,p)\). If \(r_l\in H\) then \(l\ne j_i\) for
every \(i\). By \eqref{off} and \eqref{params},
\[
 \sup\{\norm{y_{j_i}}_{1,l}:i,l\ge n,\ r_l\in H\}
                 \le512w_n+80\cdot2^{-n}.
\]
Indeed \(j_i\ge i\), so \(L_{j_i-1}/L_{j_i}\le 2^{-j_i}\le2^{-n}\)
for \(i\ge n\). In particular \eqref{vanish} holds for this \(H\),
even if \(p\) is a limit from below of elements of \(F\). For
\(p=1\) the set \(H\) is empty.

For each \(m\in\N\) apply Lemma~\ref{select} to choose \(m\) terms
\(x_1<\cdots<x_m\) of \((y_{j_i})_i\) with \(m\le\min\supp x_1\).
Write \(g_1^*,\ldots,g_m^*\) for the corresponding functionals.
They are very fast growing and admissible, since
\(m\le\min\supp x_1\le\min\supp g_1^*\). For
\(x=\sum_{i=1}^m\la_i x_i\) we have \(g_i^*(x)=\la_i g_i^*(x_i)\).
As all their associated exponents are \(p\), \eqref{lower} gives
\begin{equation}\label{lp}
                 \norm{x}\ge(\theta^2/2)\norm{\laa}_p .
\end{equation}

For \(1\le t<p_2\) let
\[
                 P_t=\max\big(\{1\}\cup\{L_l:t_l<t\}\big).
\]
This is finite since \(t_l\uparrow p_2\). Put \(K=K_p\) for
\(x_1,\ldots,x_m\) and assume \(\norm{\laa}_p\le1\).
The functionals of order-\(0\) and those of order-\(1\) of size \(l\)
with \(t_l\ge p\) are bounded in modulus on \(x\) by \(128+2\theta K\),
by \eqref{key}. For \(t_l<p\), since \(\norm{\laa}_{p_2}\le1\),
\eqref{Bbound} gives
\[
                \norm{x}_{1,l}\le\theta K+20\cdot128 P_p .
\]
If \(f=\theta\sum_{q=1}^d c_q f_q\) is of order-\(2\), we use
\eqref{selected} for the terms with \(\rv{f_q}<p\) and \eqref{key}
with \(t=u=p\) for the remaining terms. This yields
\[
                |f(x)|\le129+\theta K+128+2\theta K.
\]
Including the coordinate functionals, we obtain
\(K\le2560P_p+3\theta K\). The resulting upper estimate depends
on \(p\) but is independent of \(m\). By \eqref{lp} and
Lemma~\ref{finite} we have \(G\subset\K(Y)\). Consequently
\[
                F=\overline{G\cup\{p_2\}}\subset\K(Y).
\]
The separate inclusion of \(p_2\) is needed when \(p_2\) is isolated.
\end{proof}

\begin{remark}\label{pointwise}
To see the distinction between \eqref{vanish} for \(H\) and for
each singleton in \(H\), suppose that \(H\cap G\) is infinite.
Choose \(j_1<j_2<\cdots\) with the \(r_{j_i}\)'s distinct and in
\(H\), and choose successive \(y_{j_i}\)'s as in
Proposition~\ref{pairs}. For each fixed \(r\in H\), after omitting
at most one term, \(r_l=r\) implies \(l\ne j_i\). Thus \eqref{off}
gives \eqref{vanish} for \(\{r\}\). On the other hand,
\(\norm{y_{j_i}}_{1,j_i}>\theta/2\) for every \(i\), so that
\eqref{vanish} fails for \(H\).
\end{remark}

\section{The set of Krivine \texorpdfstring{\(p\)'s of the space \(X\)}{p's of the space X}.}\label{exclude}

We follow the proof of \cite[Theorem~7.3]{BFM}. For \(p\)
in a gap of \(F\) we must consider all exponents above the gap
at once. We first give the estimate corresponding
to \cite[Lemma~7.1]{BFM}. We shall need it for a part of a
functional, possibly with a different exponent at each successor.

\begin{lemma}\label{uppergap}
Let \(1\le p<v\le\infty\) and let \(z_1<\cdots<z_n\) be a
normalized block sequence satisfying
\[
  \Big\|\sum_{i=1}^n\la_i z_i\Big\|
           \le C\norm{(\la_i)_{i=1}^n}_p
\]
for every choice of scalars. If \(f=\eta\sum_{q=1}^d c_q f_q\)
is as in Section~\ref{basic} and \(J\subset\{1,\ldots,d\}\) is
such that \(\rho_q\ge v\) for every \(q\in J\), then
\begin{equation}\label{high}
  \Big|\eta\sum_{q\in J}c_q f_q\Big(\sum_{i=1}^n z_i\Big)\Big|
                    \le n^{1/v}+2\theta C n^{1/p}.
\end{equation}
\end{lemma}
\begin{proof}
We may assume \(J\ne\varnothing\). Delete the terms outside \(J\).
In \eqref{holder} with \(t=v\) the first term is at most \(n^{1/v}\).
In the second term use the \(\ell_p\) norm in place of the
\(\ell_v\) norm and apply \eqref{overlap} with \(K_p\le C\).
This gives the estimate since \(\eta\le\theta\).
\end{proof}

As in \cite[Theorem~7.3]{BFM} we shall consider several sequences
having their first vector in common. We retain the whole sum of the remaining
vectors of each sequence. This allows us to estimate separately the
contribution of the successors on either side of the gap.

\begin{theorem}\label{gap}
For every \(p\in[1,\infty]\setminus F\) there exist \(K\in\N\)
and \(\eps>0\) so that no block sequence \((x_i)_{i=1}^K\) in \(X\)
is \((1+\eps)\)-equivalent to the unit vector basis of \(\ell_p^K\).
\end{theorem}

\begin{proof}
Suppose first that \(p\notin[p_1,p_2]\). If \(\ell_p\) were
finitely block represented in \(X\), Proposition~\ref{universal}
would give
\((\theta/2)m^{1/p_2}\le m^{1/p}\le4m^{1/p_1}\)
for all \(m\), which is impossible.

Otherwise set \(a=\max(F\cap[1,p])\) and \(b=\min(F\cap[p,\infty])\).
Closedness gives \(a<p<b\) and \(F\cap(a,b)=\varnothing\).
Choose \(p<v<b\). In particular \(p\) and \(v\) are finite,
even if \(b=\infty\). Recall that
\(P_v=\max(\{1\}\cup\{L_j:t_j<v\})\) is finite.

Choose \(N\ge3\) sufficiently large and then \(C>1\) sufficiently
close to one so that
\begin{align}
 20P_v N^{1/p_2}+\theta C N^{1/p}&< C^{-1}N^{1/p},\label{smallj}\\
 \delta=C^{-1}N^{1/p}-C(N-1)^{1/p}&>0,\label{delta}\\
 \gamma=C^{-1}N^{1/p}-1-N^{1/v}-3\theta C N^{1/p}&>0.\label{gamma}
\end{align}
This is possible since \(p<v<p_2\) and \(3\theta<1\). Indeed for
\(C=1\), \eqref{smallj} and \eqref{gamma} hold for all sufficiently
large \(N\), and \eqref{delta} holds for every \(N\). Next choose
\(M\in\N\) so that
\begin{equation}\label{many}
\gamma M^{1/a}> C\big(M(N-1)\big)^{1/p}.
\end{equation}
This is possible since \(a<p\). Let \(K=\max\{M,N\}+1+M(N-1)\)
and choose \(0<\eps<C-1\).

Suppose that there exists a block sequence as in the statement
which is \((1+\eps)\)-equivalent to the unit vector basis of
\(\ell_p^K\). Omit the first \(\max\{M,N\}\) terms, normalize the
remaining ones and write them in successive order as
\[
 x_1<x_2^1<\cdots<x_N^1<x_2^2<\cdots<x_N^2<\cdots<x_2^M<\cdots<x_N^M.
\]
Then \(\min\supp x_1>\max\{M,N\}\). Normalization costs at most
a second factor of \(\sqrt{1+\eps}\) on either side. As
\(1+\eps<C\), the norm of every nonzero
linear combination of these vectors is strictly between \(C^{-1}\)
and \(C\) times the \(\ell_p\) norm of its coefficients. For
\(1\le m\le M\) put \(z^m=\sum_{i=2}^N x_i^m\) and
use the strict lower estimate and symmetry of \(W\) to choose
\(g_m\in W\) with
\begin{equation}\label{gm}
                  g_m(x_1+z^m)>C^{-1}N^{1/p}.
\end{equation}
By Remark~\ref{restriction} we may and do assume that
\begin{equation}\label{local}
     \supp g_m\subset \supp x_1\cup\supp z^m .
\end{equation}
The value in \eqref{gm} is unchanged. The use of a common \(x_1\)
will bound the number of successors of each \(g_m\) by the same
integer.

We first show that \(g_m\) is of order-\(2\). The coordinate
functionals are ruled out by \eqref{gamma}. By \eqref{high} and
\eqref{gamma} the same is true for the functionals of order-\(0\)
and those of order-\(1\) of size \(j\) with \(t_j\ge v\).
If \(t_j<v\), since \(N<\min\supp x_1\), Lemma~\ref{large}(ii)
gives
\[
 \norm{x_1+z^m}_{1,j}\le\theta C N^{1/p}+20P_v N^{1/p_2},
\]
and we apply \eqref{smallj}. Write
\[
 g_m=\theta\sum_{q=1}^{d_m}c_{m,q}f_{m,q},\qquad
 \rho_{m,q}=r_{s(f_{m,q})}.
\]
Thus \((f_{m,q})_{q=1}^{d_m}\) is an admissible and very fast growing
sequence of functionals of order-\(1\), and
\((c_{m,q})_{q=1}^{d_m}\in\D((\rho_{m,q})_{q=1}^{d_m})\).
As the supports of the successors are disjoint and the coefficients
are nonzero, \eqref{local} holds for each \(f_{m,q}\) as well.
By \eqref{gm} and \eqref{delta},
\[
 g_m(x_1)>C^{-1}N^{1/p}-C(N-1)^{1/p}=\delta .
\]
Likewise \(g_m(x_N^m)>\delta\), on subtracting the other \(N-1\)
terms. In particular,
\begin{equation}\label{dcount}
                 d_m\le\min\supp f_{m,1}\le\max\supp x_1
\end{equation}
and the following integer is well defined.
\[
 q_m=\min\{q:\min\supp x_2^m\le\max\supp f_{m,q}\}.
\]
If \(q>q_m\), then
\(\max\supp f_{m,q-1}\ge\max\supp f_{m,q_m}\ge\min\supp x_2^m\).
By very fast growth,
\begin{equation}\label{support}
 \begin{split}
   (\min\supp x_2^m)^2&<\min\supp f_{m,q},\\
        \min\supp x_2^m&<s(f_{m,q}).
 \end{split}
\end{equation}
It follows from \eqref{local} and \eqref{support} that
\(\supp f_{m,q}\subset\supp z^m\) whenever \(q>q_m\).

Set
\[
 I_m=\{q>q_m:\rho_{m,q}\le a\},\qquad
 J_m=\{q>q_m:\rho_{m,q}\ge b\},
\]
where the indices are taken up to \(d_m\), and put
\[
 h_m=\theta\sum_{q\in I_m}c_{m,q}f_{m,q},\qquad
 h'_m=\theta\sum_{q\in J_m}c_{m,q}f_{m,q}.
\]
Since \(\rho_{m,q}\in F\), these two sets exhaust the indices
after \(q_m\). If \(b=\infty\) we have \(J_m=\varnothing\), since
every \(r_j\) is strictly less than \(p_2\). We claim that
\begin{equation}\label{low}
                              h_m(z^m)>\gamma .
\end{equation}
Indeed, the terms with \(q<q_m\) vanish on \(z^m\). The term with
\(q=q_m\) has absolute value on \(z^m\) at most
\(\theta C(N-1)^{1/p}\). By \eqref{high},
\[
       |h'_m(z^m)|\le (N-1)^{1/v}+2\theta C(N-1)^{1/p}.
\]
As \(|g_m(x_1)|\le1\), it follows from \eqref{gm} that
\[
 h_m(z^m)>C^{-1}N^{1/p}-1-N^{1/v}-3\theta C N^{1/p}
          =\gamma,
\]
proving the claim. In particular \(q_m<d_m\) and \(I_m\ne\varnothing\)
for every \(m\).

We shall show, as in \cite[Theorem~7.3, (32)]{BFM}, that
\begin{equation}\label{merge}
 h=\frac1{M^{1/a'}}\sum_{m=1}^M h_m
   =\theta\sum_{m=1}^M\sum_{q\in I_m}
                        \frac{c_{m,q}}{M^{1/a'}}f_{m,q}\in W .
\end{equation}
Observe that this is a single operation of order-\(2\) on the
functionals \(f_{m,q}\). All the retained representations occur
together in some \(W_n\), since there are only finitely many of
them. We verify the three requirements.

\begin{enumerate}
\item[\rm (i)] Within each group the functionals are very fast growing. If \(f\) and
\(g\) are respectively the last functional of group \(m-1\) and
the first of group \(m\), then \(\max\supp f\le\max\supp z^{m-1}
<\min\supp x_2^m\). By \eqref{support},
\[
 \begin{aligned}
  (\max\supp f)^2 &<(\min\supp x_2^m)^2<\min\supp g,\\
  \max\supp f &<\min\supp x_2^m<s(g).
 \end{aligned}
\]
Thus the entire sequence is very fast growing.
\item[\rm (ii)] By \eqref{dcount}, since \(M<\min\supp x_1\),
\[
 \sum_{m=1}^M\#I_m\le M\max\supp x_1<(\min\supp x_2^1)^2.
\]
The last quantity is smaller than the minimum support of the
first remaining functional, by \eqref{support}. This gives
admissibility.
\item[\rm (iii)] For each \(m\) the vector
\((c_{m,q})_{q\in I_m}\) belongs to
\(\D((\rho_{m,q})_{q\in I_m})\), and \(\rho_{m,q}\le a\)
for every \(q\in I_m\). Apply Lemma~\ref{coeff}(ii) with \(t=a\)
and \(\mu_m=M^{-1/a'}\). To see explicitly why the different
exponents cause no loss, if \(a>1\) we have
\[
  \sum_{m=1}^M\ \sum_{\substack{q\in I_m\\\rho_{m,q}>1}}
  \left|\frac{c_{m,q}}{M^{1/a'}}\right|^{\rho_{m,q}'}
  \le \frac1M\sum_{m=1}^M\
  \sum_{\substack{q\in I_m\\\rho_{m,q}>1}}|c_{m,q}|^{\rho_{m,q}'}
  \le1 ,
\]
since \(\rho_{m,q}'\ge a'\) on these indices. For \(\rho_{m,q}=1\)
we need only the bound on the modulus. If \(a=1\) all
\(\mu_m=1\) and this last condition suffices for all the terms.
\end{enumerate}
This proves \eqref{merge}. Since \(\supp h_m\subset\supp z^m\),
\[
 \begin{aligned}
  C\big(M(N-1)\big)^{1/p}
   &\ge\Big\|\sum_{m=1}^M z^m\Big\|
     \ge h\Big(\sum_{m=1}^M z^m\Big)\\
   &=M^{-1/a'}\sum_{m=1}^M h_m(z^m)>\gamma M^{1/a},
 \end{aligned}
\]
contrary to \eqref{many}.
\end{proof}

\begin{proof}[Proof of the main theorem]
By Proposition~\ref{inclusion} and Theorem~\ref{gap},
\(\K(Y)=F\) for every block subspace \(Y\) of \(X\). We finish
by showing that \(X\) is reflexive. Suppose a block sequence were
equivalent to the unit vector basis of \(\ell_s\), where \(s=1\)
or \(s=\infty\). If \(A,B\) are lower and upper \(\ell_s\) estimates for this
sequence, the coefficient vector of each normalized block of the
sequence has \(\ell_s\) norm in \([1/B,1/A]\). Thus every sequence
of such successive blocks has lower and upper \(\ell_s\) estimates
\(A/B\) and \(B/A\), respectively, by disjointness of the coefficient
vectors as in Lemma~\ref{finite}.
Comparing sums of \(m\) terms in normalized finite representations
of \(\ell_p\) with these estimates forces \(p=s\) for every \(p\)
in the Krivine set of the sequence. This contradicts \(p_1<p_2\).
\par
If the basis of \(X\) were not shrinking, there would be an
\(x^*\in X^*\) of norm one whose restrictions to all tails of the
basis have norm greater than some \(\delta>0\). Approximating by
finite vectors in successive tails, we would obtain normalized
blocks \(z_1<z_2<\cdots\) with \(x^*(z_i)>\delta\). By
unconditionality,
\(\norm{\sum_i\la_i z_i}\ge\delta\sum_i|\la_i|\), a contradiction.
If the basis were not boundedly complete, there would exist a series
\(\sum_i a_i e_i\) with partial sums bounded by \(D\) and successive
intervals \(E_k\) so that \(z_k=\sum_{i\in E_k}a_i e_i\) satisfies
\(\norm{z_k}\ge\delta>0\) for all \(k\). Again by unconditionality,
\[
 \delta\max_k|\la_k|\le\Big\|\sum_k\la_k z_k\Big\|
                         \le D\max_k|\la_k|
\]
for every finitely supported sequence of scalars, a contradiction.
Thus the basis is shrinking and boundedly complete. To see
directly that \(X\) is reflexive, let \(x^{**}\in X^{**}\).
The partial sums of \(\sum_i x^{**}(e_i^*)e_i\) have norm at most
\(\norm{x^{**}}\), since the basis projections have norm one.
By bounded completeness they converge to some \(x\in X\).
The canonical image of \(x\) agrees with \(x^{**}\) on each
\(e_i^*\), and hence on \(X^*\) since the basis is shrinking.
\end{proof}

\medskip
\noindent\phantomsection\label{lean-verification}\textit{Lean verification.}
Lean~4 has verified a formal version of the main theorem for real
Banach spaces, assuming the finite Krivine theorem. This input is
stated as \texttt{FiniteTheorem} and is not proved in the project.
The singleton case does not use it. The formal proof includes
reflexivity when \(F\) has at least two points. Exponents are
recorded as \(1/p\), with \(1/\infty=0\). Lean checks the formal
statement and proof. Their correspondence with the argument
above remains a matter of mathematical review.

The sources, guide and axiom audit are available at
\begin{center}
\href{https://github.com/kbeanland/stabilized-krivine-lean}{\texttt{github.com/kbeanland/stabilized-krivine-lean}}.
\end{center}
\noindent
For the version checked here, download
\href{https://github.com/kbeanland/stabilized-krivine-lean/tree/d876bafa006e607f0fb9db1c615de3037a8b4616}{revision \texttt{d876bafa}}.
The statement is \texttt{main\_theorem} in \texttt{Krivine/Main.lean}.
The file \texttt{README.md} explains how to install the dependencies
and run \texttt{./check.sh} to reproduce the verification.

\end{document}